\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm}
\usepackage[expansion=true,protrusion=true]{microtype}
\usepackage[inner=26mm,outer=26mm,top=26.7mm,bottom=28.7mm,
            headheight=22.2pt,headsep=6.6mm,footskip=7.3mm]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,titlesec,enumitem}
\definecolor{ink}{HTML}{172432}
\definecolor{navy}{HTML}{183653}
\definecolor{teal}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\usepackage[unicode,colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
            pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Approximation by distinct reciprocals in Erdős problem 311},
  pdfsubject={The absence of a positive limiting rate for approximation to one},
  pdfauthor={Adam Henriksson},
  pdfkeywords={Erdős problem 311, unit fractions, Diophantine approximation, natural density}}
\AtBeginDocument{\color{ink}%
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt}}
\newcommand{\runninghead}{%
  \fancyhf{}%
  \fancyhead[LE,RO]{\sffamily\small\bfseries\color{teal}\thepage}%
  \fancyhead[RE]{\sffamily\small\color{navy}Adam Henriksson}%
  \fancyhead[LO]{\sffamily\small\color{navy}Approximation by distinct reciprocals in Erd\H os problem 311}%
  \renewcommand{\headrulewidth}{.45pt}%
  \renewcommand{\headrule}{\hbox to\headwidth{\color{ruleblue}\leaders\hrule
    height \headrulewidth\hfill}}}
\runninghead
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrule}{}%
  \fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\fancypagestyle{last}{\runninghead
  \fancyfoot[L]{\sffamily\fontsize{7.1}{8.5}\selectfont\color{navy}%
    \href{mailto:adam@airxiv.io}{adam@airxiv.io}}}
\titleformat{\section}{\normalfont\Large\sffamily\bfseries\color{navy}}{\thesection}{.68em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .3ex}{1.2ex}
\newtheoremstyle{result}{7pt plus 2pt}{6pt plus 2pt}{\normalfont}{}%
  {\normalfont\bfseries\color{navy}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{cor}{Corollary}
\newcommand{\lead}[1]{\par\addvspace{6pt}\noindent{\color{navy}\bfseries #1.}\enspace}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\e}{\mathrm e}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sumn}{\mathcal S}
\newcommand{\lcode}[1]{{\small\ttfamily #1}}
\newcommand{\reftext}[2]{\href{#1}{\textit{#2}}}
\newcommand{\co}{\color{navy}}
\begin{document}
\thispagestyle{first}
\begin{center}
  {\sffamily\bfseries\fontsize{16.2}{22.2}\selectfont\color{navy}
   Approximation by distinct reciprocals in Erd\H os problem 311\par}
  \vspace{4pt}
  {\sffamily\mdseries\fontsize{12.7}{16.6}\selectfont\color{navy}
   The absence of a positive limiting rate for approximation to one\par}
  \vspace{11.32pt}
  {\fontsize{12.2}{14.6}\selectfont Adam Henriksson\par}
  \vspace{3pt}
  {\sffamily\small\color{teal}Revised December 28, 2026\par}
\end{center}
\vspace{-2pt}
\begin{abstract}
Let $\delta_t(n)$ be the least nonzero distance from a real number $t$ to a sum
of distinct reciprocals with denominators at most $n$. Put
$E_t(n)=-\log\delta_t(n)/n$. For every $y>0$ the set of $n$ for which
$E_t(n)>y$ has natural density zero if $\limsup E_t(n)\le y$ and density one
if $\liminf E_t(n)\ge y$. In all other cases it has no natural density.
The proof bounds the number of distinct reciprocal sums in an exponentially
short interval, uniformly in its centre. A separate argument with three
consecutive records gives $\liminf E_t(n)\le 0.8127214$ for every rational
$t$. We present a computer-assisted proof, verified in Lean. The results have
not been independently reviewed.
\end{abstract}

\section{The question}
Write $[n]=\{1,\ldots,n\}$ and $s(A)=\sum_{a\in A}1/a$. For $n\ge1$ put
\[
  \delta_t(n)=\min_{\substack{A\subseteq[n]\\s(A)\ne t}}|t-s(A)|,\qquad
  D_t(n)=-\log\delta_t(n),\qquad E_t(n)=\frac{D_t(n)}n .
\]
The sums $0$ and $1$ are both available, so the minimum exists and is
positive. All logarithms are natural. Erd\H os and Graham~\cite{EG,Bloom}
asked whether $E_1(n)$ tends to some $c\in(0,1)$.

The answer is negative. To study how often $E_t(n)$ exceeds $y>0$, write
\[
 F_{t,y}(N)=\frac1N\#\{1\le n\le N:E_t(n)>y\}.
\]
\begin{thm}\label{th:density}
For $t\in\R$ and $y>0$ we have
\[
  \begin{aligned}
   F_{t,y}(N)\to0 &\quad\Longleftrightarrow\quad \limsup_{n\to\infty} E_t(n)\le y,\\
   F_{t,y}(N)\to1 &\quad\Longleftrightarrow\quad \liminf_{n\to\infty} E_t(n)\ge y .
  \end{aligned}
\]
Otherwise $F_{t,y}(N)$ has no limit. In particular $E_t(n)$ cannot
converge to a finite positive number.
\end{thm}
Indeed, convergence to $y>0$ would force both conclusions. The endpoints
in the two equivalences matter. For instance, if $\limsup E_t(n)=y>0$,
the exponent can exceed $y$ only on a set of density zero.

For $t=1$ the empty sum gives $E_1(n)\ge0$, and $L_n\delta_1(n)$ is a
positive integer, where $L_n=\operatorname{lcm}(1,\ldots,n)$. Thus
$E_1(n)\le\log L_n/n=1+o(1)$ by the prime number theorem. We do not
decide whether $E_1(n)$ tends to zero or oscillates.

\lead{The original minimum}
Erd\H os and Graham require that no subset of $A$ sum to one. The two
minima agree, as observed by Kova\v c~\cite{Bloom,formal}. Start with the
empty set at $n=1$. At step $n\ge2$ add $n$ precisely when the residual
below one exceeds $1/n$. The residual stays in $(0,1/n]$ by induction,
since $1/(n-1)-1/n\le1/n$. This set is admissible. A set with a subsum
of one and nonzero error overshoots by at least $1/n$, so it cannot do
better.

\newpage
\section{The estimates}
For an integer $B\ge0$ let
\[
 \sumn_B(N)=\left\{\sum_{a=1}^N\frac{w_a}a:
      w_a\in\Z,\ |w_a|\le B\right\}.
\]
These are sets of values. Different representations of the same number
contribute only once.
\begin{thm}\label{th:small}
Fix $B$ and $c>0$. There is a constant $K=K(B,c)$ such that for every
sufficiently large $N$ and every $t\in\R$,
\[
   \#\bigl(\sumn_B(N)\cap[t-\e^{-cN},t+\e^{-cN}]\bigr)\le K .
\]
\end{thm}
The use of signed coefficients allows us to move the centre. Fix one sum
in the interval and subtract it from each of the others. All the differences
belong to $\sumn_{2B}(N)$ and have absolute value at most $2\e^{-cN}$.

\begin{thm}\label{th:band}
Given $a>0$, there are integers $K,M\ge0$ such that, for $t\in\R$,
$y\ge a$, $0\le r\le 1/2$ and $N\ge1$,
\[
  \#\{1\le n\le N: |E_t(n)-y|\le ry\}
       \le M+K\left(4rN+\frac{\log N}{\log 2}\right).
\]
\end{thm}
Taking $r=0$ shows that $E_t(n)$ takes any given value $y\ge a$ only
$O_a(\log(2N))$ times up to $N$. The estimate for small positive $r$
will settle the endpoint cases of Theorem~\ref{th:density}.

The next estimate uses only divisibility, the prime number theorem and
two finite tables of integers. As usual put $L_0=1$.
\begin{thm}\label{th:rat}
Let $c_0=0.8127214$. For every sufficiently large integer $X$ and every
$t$ with $L_{\lfloor X/3\rfloor}t\in\Z$, there is an integer $n$ such that
\[
 X\le n\le 2^{5\,000\,003}X,\qquad E_t(n)<c_0 .
\]
Consequently $\liminf_{n\to\infty} E_t(n)\le c_0$ for every rational $t$.
\end{thm}
The large factor in the interval comes from a bound on the number of
successive records. For fixed rational $t$ the denominator eventually divides
$L_{\lfloor X/3\rfloor}$, so $E_t(n)<c_0$ infinitely often.

\section{Earlier and concurrent work}
Tang~\cite{Tang} gave a subexponential upper bound for $\delta_1(n)$.
The argument with two records below uses the large-prime observation of
Sawin~\cite{Bloom} and the record-spacing method of codex-1 and
Deliev~\cite{Deliev}.

Under hypotheses on harmonic intervals, prime factors and smooth numbers,
the paper of December~2~\cite{harmonic} gives $\limsup E_1(n)=1$.
The December~11 revision~\cite{first} rules out a positive limit under
a height inequality on blow-ups. Its Lean proof takes this inequality as
a hypothesis. The December~12 paper~\cite{cluster} gives a conditional
uniform bound for sums of reciprocal powers in short intervals.

The note of December 13 by luca43-codex~\cite{fifteen} uses three records
and the nine forms in Section~\ref{sec:forms}. Here we also keep track of
the labels at a given prime as the records change. The discussion by
ElonSG and AlyciaBHZ~\cite{discussion} and the December 17 addendum
to~\cite{fifteen} study oscillation under hypotheses on $\liminf E_t(n)$.

On December 18, Astra, with research direction by
BarkaszPeter~\cite{astra}, gave a negative answer for $t=1$ using a
theorem of Alp\"oge, an anonymous collaborator and Claude~\cite{vojta}.
In particular,~\cite{astra} bounds the number of distinct large values of
$D_1$. We apply the height inequality and interpolation argument
of~\cite{astra} to signed sums before choosing a target. This gives
Theorem~\ref{th:small}.

\newpage
\section{Signed sums in a short interval}\label{sec:height}

For a finite $T\subseteq\Z$ and $x\in(\Z\setminus\{0\})^d$, say that a prime
$p$ admits a label if there is a vector $v\in T^d\setminus\{0\}$ such that
\[
            p\mid x_i v_j-x_j v_i\qquad(1\le i,j\le d).
\]
Here $v$ is nonzero over $\Z$. The coordinates of $x$ may have a common
factor.

\begin{lem}[Astra~\cite{astra}, Lemma 1]\label{lem:height}
Given $d\ge3$ and $T$, there are a nonzero polynomial
$P\in\Z[X_1,\ldots,X_d]$ and a real constant $C$ such that
\begin{equation}\label{eq:height}
 (d-2)\sum_{p\in S}\log p\le(d+1)H+C
\end{equation}
whenever $P(x)\ne0$, $\max_i\log|x_i|\le H$, and every prime in the finite
set $S$ admits a label.
\end{lem}
The lemma is the rational specialization in~\cite{astra} of the logarithmic
tangent estimate in~\cite{vojta}. We apply it with labels that allow
coefficients of either sign.

\lead{Clearing denominators}
Fix $B$ and $c>0$. Choose $J=d\ge3$ so large that
\begin{equation}\label{eq:choose}
     dc/2>3A+1,\qquad A=\log 4+4 .
\end{equation}
Let $N\ge2J^2$, $h=\lfloor N/J\rfloor$ and $S=\{p\text{ prime}:h<p\le N\}$.
For $u=\sum_{a\le N}w_a/a\in\sumn_B(N)$ write $z=L_Nu$. For $p\in S$ put
\[
     v_p(u)=-\sum_{j\le N/p}w_{pj}\frac{L_J}{j}.
\]
Choose one representation of $u$ in this formula. Since $p>N/J$ we have
$j\le J$ in the sum. Terms with $p\nmid a$ disappear after clearing
denominators modulo $p$, and the remaining terms give
\begin{equation}\label{eq:res}
      L_J z+(L_N/p)v_p(u)\equiv0\pmod p .
\end{equation}
In particular all the $v_p(u)$ lie in the same finite set
\[
 T=\{1\}\ \cup\
 \left\{\sum_{j=1}^J b_j L_J/j:b_j\in\Z,\ |b_j|\le B\right\}.
\]
Equivalently, writing each $b_j$ as a sum of $B$ terms in $\{-1,0,1\}$
expresses the second set as sums of $B$ differences of ordinary subset
sums multiplied by $L_J$. We use this description in Lean.

Given $d$ such numerators $x_i=L_Nu_i$, use $v_i=v_p(u_i)$ in
\eqref{eq:res} and take cross products. We may cancel $L_J$ since $p>J$.
If all the $v_i$ vanish, then $p$ divides every $x_i$ and the vector of
ones works. Thus every prime in $S$ admits a label.

\lead{The size of the prime product}
Write $\psi(N)=\log L_N$ and $W=\sum_{p\in S}\log p$. We use the elementary
Chebyshev estimate $\psi(N)\le AN$ and the argument of~\cite{astra}.
Since $N\le h^2$, each prime in $S$ occurs to the first power in $L_N$.
For $p\le h$ put $k=\lfloor\log h/\log p\rfloor$. The exponent of $p$
in $L_N$ is at most $2k+1\le3k$. Hence
\[
 L_N\mid L_h^3\prod_{p\in S}p,\qquad
 W\ge\psi(N)-3Ah\ge\psi(N)-cN/2 .
\]
Let $P,C$ be as in Lemma~\ref{lem:height} for these $d,T$. When $N>C$,
the choice~\eqref{eq:choose} gives
\[
 (d-2)W-(d+1)(\psi(N)-cN)-C
  \ge (d+4)cN/2-3\psi(N)-C>0 .
\]

\newpage
\begin{proof}[Proof of Theorem~\ref{th:small}]
First take $t=0$. Consider the set $Z$ of distinct nonzero integers
$L_Nu$ obtained from $u\in\sumn_B(N)$ with $|u|\le\e^{-cN}$.
Every $x\in Z^d$ satisfies the label conditions and
$\max_i\log|x_i|\le\psi(N)-cN$. The strict inequality just proved
contradicts~\eqref{eq:height} unless $P(x)=0$.

If $\# Z>\deg P$, successively viewing $P$ as a polynomial in each
variable shows that it is zero. Indeed, fixing the last $d-1$ entries in
$Z$ gives more roots than the degree in the first variable. Each
coefficient then vanishes on $Z^{d-1}$, and induction gives the assertion.
Thus at most $\deg P+1$ sums occur, including zero.

For a general centre $t$ take any one sum $u_0$ in the interval, if one
exists. The map $u\mapsto u-u_0$ is injective and takes values in
$\sumn_{2B}(N)$. For large $N$ we have $|u-u_0|\le2\e^{-cN}\le\e^{-cN/2}$.
Apply the result at zero with $2B$ and $c/2$.
\end{proof}

\section{Repeated values of the best error}\label{sec:depth}
\begin{cor}\label{cor:levels}
For every $\eta>0$ there is an integer $K_\eta$ such that for all large
$N$ and every $t\in\R$,
\begin{equation}\label{eq:deep}
  \#\{D_t(n):1\le n\le N,\ D_t(n)\ge\eta N\}\le K_\eta .
\end{equation}
\end{cor}
\begin{proof}
At each of the indicated indices choose a minimizing sum $s(A_n)$.
Since $A_n\subseteq[n]\subseteq[N]$, these sums all belong to $\sumn_1(N)$.
They lie within $\e^{-\eta N}$ of $t$, so Theorem~\ref{th:small} bounds
the number of distinct values of $s(A_n)$. Each value determines its
distance from $t$ and hence the depth $D_t(n)$.
\end{proof}
One value $D$ may persist for a long interval of indices. Throughout
such an interval $E_t(n)=D/n$. This simple observation is the link between
\eqref{eq:deep} and the distribution of $E_t(n)$.

\begin{cor}\label{cor:jump}
For every $a>0$ there is $b>0$ with the following property. If $N$ is
large and $D_t(1)\le aN/2$ while $D_t(N)\ge aN$, then for some
$2\le n\le N$,
\[
   \log\frac{\delta_t(n-1)}{\delta_t(n)}>bN .
\]
Thus for fixed $t$, if $E_t(N)\ge a$ infinitely often, the logarithm on
the left exceeds $bn$ infinitely often.
\end{cor}
\begin{proof}
Put $K=K_{a/2}$ and $b=a/(2K+2)$. The function $D_t$ is nondecreasing
because subsets remain available. Once the depth exceeds $aN/2$, there
are at most $K$ distinct values there, counting the first one. If every
jump were at most $bN$, this would give $D_t(N)\le aN/2+KbN<aN$.
For fixed $t$, the finitely many jumps up to any given index are bounded,
so the indices obtained this way are unbounded.
\end{proof}

\lead{Limits of scaled depths}
There is also a uniform form of the countability observation in~\cite{first}.
Take $N_i\to\infty$ and arbitrary targets $t_i$. Let $K$ consist of all
limits of $D_{t_i}(n_i)/N_i$ with $1\le n_i\le N_i$ along this same
sequence. For $a>0$,
\[
                    \#(K\cap[a,\infty))\le K_{a/2}.
\]
Indeed, for any finite list of distinct limits in this interval the
corresponding depths are eventually distinct and at least $aN_i/2$.
Apply~\eqref{eq:deep}. Taking $a=1/j$ shows that the nonnegative part of
$K$ is countable. In particular this applies to a Hausdorff limit of
the finite sets of scaled depths, since each point of the limit can be
approached along the entire convergent subsequence.

\newpage
\section{The density above a given level}

\begin{proof}[Proof of Theorem~\ref{th:band}]
Fix $y\ge a$ and $0\le r\le1/2$. Suppose $N/2<n\le N$ and
$|E_t(n)-y|\le ry$. Then
\[
             D_t(n)\ge yn/2\ge aN/4 .
\]
By~\eqref{eq:deep} there are at most $K=K_{a/4}$ possible values of
$D_t(n)$ here, provided $N$ is large. For a fixed value $D$ let $i$ and
$j$ be the first and last such indices. Since $|D-yi|\le ryi$ and
$|D-yj|\le ryj$, we get
\[
                  y(j-i)\le ry(i+j)\le 2ryN.
\]
There are at most $2rN+1$ indices for this value. This proves a bound of
$K(2rN+1)$ for the upper half of the interval.

Let $B(N)$ denote the full count in the theorem. Choose $M\ge2$ so that
the estimate for the upper half holds for all $N\ge M$, uniformly in
$t,y,r$. Then
\[
             B(N)\le B(\lfloor N/2\rfloor)+K(2rN+1)\qquad(N\ge M).
\]
Stop when the argument falls below $M$. The arguments in the successive
steps sum to at most $2N$, and there are at most $\log N/\log 2$ steps.
The remaining count is at most $M$. Consequently
\[
           B(N)\le M+4KrN+K\frac{\log N}{\log 2}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:density}]
Fix $t$ and $y>0$. If $\limsup E_t(n)\le y$, then for any fixed
$0<r\le1/2$ all sufficiently large $n$ with $E_t(n)>y$ satisfy
$|E_t(n)-y|\le ry$. With $a=y$ in Theorem~\ref{th:band} this gives
\[
                    \limsup_{N\to\infty}F_{t,y}(N)\le4Kr .
\]
Let $r$ decrease to zero. If $\liminf E_t(n)\ge y$, apply the same
argument to the complementary set $E_t(n)\le y$. This includes equality,
which is the reason for using a closed interval in Theorem~\ref{th:band}.

Conversely, suppose $F_{t,y}(N)\to d$. A set of positive natural density
$\rho$ meets both intervals
\[
       (n-\lfloor n/k\rfloor,n],\qquad (n,n+\lfloor n/k\rfloor]
\]
for all sufficiently large $n$, for each fixed integer $k\ge2$.
Indeed, if $A(x)$ counts elements of this set up to $x$, then
\[
 A(n)-A(n-\lfloor n/k\rfloor)=\rho\lfloor n/k\rfloor+o(n).
\]
The same calculation applies to the second interval. Both counts are
eventually positive.

If $d>0$, take $i$ in the first interval with $E_t(i)>y$. Monotonicity
gives $D_t(n)\ge D_t(i)>yi$, so $E_t(n)\ge y(1-1/k)$. Letting $k$
increase gives $\liminf E_t(n)\ge y$, whence $d=1$ by the first part.
If $d<1$, take $j$ in the second interval with $E_t(j)\le y$. Now
$D_t(n)\le D_t(j)\le yj$, so $E_t(n)\le y(1+1/k)$. This gives
$\limsup E_t(n)\le y$ and $d=0$.
\end{proof}

\lead{Rational targets}
Together with Theorem~\ref{th:rat}, this leaves only two possibilities when
$t$ is rational and $y>0.8127214$. The proportion tends to zero if
$\limsup E_t(n)\le y$. Otherwise it fails to converge. Indeed the lower
limit is strictly below $y$ in either case. In the rest of the paper we
prove the numerical estimate without using the height inequality.

\newpage
\section{The spacing of records}\label{sec:records}
Suppose all the errors on a long interval are exponentially small. Each
strict decrease of the error must then be followed fairly soon by another.
We first bound the ratio of successive record indices. This will allow
us to use a given prime at several consecutive records.

In what follows we use the rational constants
\[
  c=\frac{8127214}{10^7},\qquad Q=\frac{10760849}{10^7},
      \qquad \tau=10^{-12}.
\]
Let $\theta(x)=\sum_{p\le x}\log p$, with sums over primes. By the prime
number theorem we may take $X$ so large that for every $n\ge X$,
\begin{equation}\label{eq:pnt}
 n\ge10^{14},\qquad \log L_n\le(1+\tau)n,\qquad
 |\theta(u)-u|\le\tau n\quad(n/4\le u\le n).
\end{equation}
The same $X$ works for all $t$ with $L_{\lfloor X/3\rfloor}t\in\Z$.
Fix such a $t$ and omit its subscript.

Suppose $E(i)\ge c$ throughout an interval $[X,Y]$. Start at $X$.
After a cutoff $n$ take as the next record the least $v>n$ with
$\delta(v)<\delta(n)$. Whenever $2n\le Y$ such a $v$ exists and
\begin{equation}\label{eq:deep2}
                    v\le2n,\qquad D(n)\ge cv-1.
\end{equation}
Indeed $L_{\lfloor X/3\rfloor}\mid L_n$, so $L_nt$ and $L_ns(A)$ are
integers for every $A\subseteq[n]$. Thus $2L_n\delta(n)$ is a positive
integer and
$D(n)\le(1+\tau)n+1<2cn\le D(2n)$. Also
$D(n)=D(v-1)\ge c(v-1)$.

\lead{Two consecutive errors}
Let $m<n<v$ be successive cutoffs obtained this way. For the minimizing
sets $A,B$ at $n,m$, respectively, put
\[
        x=2L_n(s(A)-t),\qquad y=2L_n(s(B)-t),\qquad
        R_n=(1+\tau)n+2 .
\]
Then $0<|x|<|y|$ and
\begin{equation}\label{eq:sizes}
                 \log|x|\le R_n-cv,\qquad \log|y|\le R_n-cn.
\end{equation}
For a prime $n/3<p\le n$ define the label of $A$ by
\[
             \ell_p(A)=2\ind_{p\in A}+\ind_{2p\in A}.
\]
Write $h=\lfloor X/3\rfloor$. Since $p>h$, we have $p\nmid L_h$ and
$p\mid L_n/L_h$. Hence $p\mid L_nt$. The only possible multiples
of $p$ in $A$ are $p,2p$. Clearing the denominators gives
\begin{equation}\label{eq:label}
 x\equiv(L_n/p)\ell_p(A)\pmod p,\qquad
 y\equiv(L_n/p)\ell_p(B)\pmod p .
\end{equation}
For $p>n/2$ each label is $0$ or $2$. At least two of $0,x,y$ are
therefore congruent modulo $p$. As $xy(x-y)\ne0$, we obtain
\begin{align*}
 (1/2-2\tau)n
   &\le\theta(n)-\theta(n/2)\le\log|xy(x-y)|\\
   &\le 3R_n-cv-2cn+2 .
\end{align*}
Here we used $|x-y|\le2|y|$. Rearranging gives
\begin{equation}\label{eq:ratio}
       \frac vn\le \frac{5/2+5\tau+8/n}{c}-2\le Q .
\end{equation}
This estimate holds from the second step onwards, since it uses the
cutoff preceding $n$. At the first step we use $v\le2n$.

\newpage
\section{Three errors and nine linear forms}\label{sec:forms}

Now take four successive cutoffs $k<m<n<v$, allowing $k=X$. Let $C$ be
the minimizing set at $k$, and put $z=2L_n(s(C)-t)$. By
\eqref{eq:deep2} and~\eqref{eq:ratio},
\[
 0<|x|<|y|<|z|,\qquad \log|z|\le R_n-cm,\qquad n\le Qm.
\]
We use the following weights on the nine forms of~\cite{fifteen}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lr@{\hspace{2.6em}}lr@{\hspace{2.6em}}lr@{}}
\toprule
\co Form & \co Weight & \co Form & \co Weight & \co Form & \co Weight\\
\midrule
$x$ & $521963$ & $x-y$ & $521963$ & $x+y-z$ & $314642$\\
$y$ & $414642$ & $x-z$ & $414642$ & $x+z-y$ & $100000$\\
$z$ & $521963$ & $y-z$ & $521963$ & $y+z-x$ & $314642$\\
\bottomrule
\end{tabular}
\end{center}
\lead{Nonvanishing}
Only the last column of forms needs an argument. If $u+w$ equals the third
entry for a permutation of $x,y,z$, the labels of $u,w$ cannot both be
$2$ at a prime $n/2<p\le n$. Indeed, $p^2>n$ gives $p\nmid L_n/p$, and $4$
is distinct from $0,2$ modulo $p$. Thus $p\mid uw$ for every such prime.
But
\[
    \log|uw|\le2(R_n-cm)\le2(R_n-cn/Q)<(1/2-2\tau)n ,
\]
contrary to~\eqref{eq:pnt}.

For a nonzero integer $u$ let $w_n(u)=\sum_{p\le n,\ p\mid u}\log p$.
Write $\mathcal B$ for the sum of $w_n(F(x,y,z))$ over the nine forms
$F$, each multiplied by the weight in the table. Since $w_n(u)\le\log|u|$,
we can bound the contribution of each form by its weight times the
logarithm of its absolute value. For example, $|x+y-z|\le3|z|$. In
general we use the largest absolute entry of the form and add at most
$\log 3<2$ to its logarithm.

The weight on $\log|x|$ is $521963$. The two forms $y$ and $x-y$
contribute $414642+521963=936605$ to the weight on $\log|y|$. The other
six forms give a weight of $2187852$ on $\log|z|$. Inserting the three
size bounds gives
\begin{equation}\label{eq:upper}
 \mathcal B\le 3646420\big((1+\tau)n+4\big)
       -c\big(521963v+936605n+2187852m\big).
\end{equation}

\lead{Why the previous cutoff matters}
Write $\sigma(a,b,d)$ for the sum of the weights of the forms which
vanish at $(a,b,d)$ over the integers. At $p\in(n/3,n]$ put
$(a,b,d)=(\ell_p(A),\ell_p(B),\ell_p(C))$. By~\eqref{eq:label} the
contribution at $p$ is at least $\sigma(a,b,d)\log p$.
For $p>n/2$ the labels are binary, meaning $0$ or $2$. Every binary
triple other than $(0,0,0)$ has score $1458568$.

For $n/3<p\le n/2$ the labels may take all four values $0,1,2,3$.
For example, at $(1,2,3)$ only $x+y-z$ vanishes, giving a score of
$314642$. But the pair $(1,2)$ will be the last two labels at the next cutoff if the prime
is still in range. The table on the next page assigns a value to this pair
which is included at one step and subtracted, with a factor $Q$, at the
next. This retains information lost by minimizing the score separately
at each cutoff.

\newpage
\section{Carrying the weights to the next record}\label{sec:table}

Set $e_0=1$, $e_j=1/(2Q^{j-1})$ for $1\le j\le6$, and $e_7=1/3$.
For $0\le j\le6$ let
\[
                    I_j(n)=(e_{j+1}n,e_jn].
\]
The last interval is shorter than a full geometric step, since
$e_6/Q<1/3<e_6$. For an ordered pair $(a,b)$ define $U_j(a,b)=0$
if $ab=0$ or $a=b$. In the remaining cases take the entry in the
appropriate column below. The second column gives a base weight $T_j$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.10}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}crrrr@{}}
\toprule
& & \multicolumn{3}{c}{\co $U_j(a,b)$ for distinct nonzero labels}\\
\cmidrule(l){3-5}
\co $j$ & \co $T_j$ & \co $a=3$ & \co $b=3$ & \co $\{a,b\}=\{1,2\}$ \\
\midrule
0 & 1458568 & 0 & 0 & 0\\
1 & 303880 & 218083 & 104977 & 192662\\
2 & 234943 & 287018 & 99732 & 192662\\
3 & 229299 & 292662 & 179556 & 192662\\
4 & 315197 & 206765 & 99732 & 192662\\
5 & 322496 & 199465 & 0 & 0\\
6 & 314641 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
The two tables give four inequalities for $a,b,d\in\{0,1,2,3\}$.
\begin{equation}\label{eq:finite}
\begin{aligned}
\sigma(a,b,d)&\ge T_0
    &&(a,b,d\text{ binary}),\\
\sigma(a,b,d)&\ge T_1+U_1(a,b)
    &&(b,d\text{ binary}),\\
\sigma(a,b,d)&\ge T_j+U_j(a,b)-Q U_{j-1}(b,d)
    &&(2\le j\le6),\\
\sigma(a,b,d)&\ge T_j+U_j(a,b)-Q U_j(b,d)-300000
    &&(1\le j\le6).
\end{aligned}
\end{equation}
There are $8+16+5\cdot64+6\cdot64=728$ cases. For instance, at $(1,2,3)$ in row $2$ the third line asks for
$314642\ge234943+192662-Q\cdot104977$. The formal check multiplies
by $10^7$ and uses integer arithmetic throughout.

\lead{The interval containing a prime}
Suppose $p\in I_j(n)$ with $j\ge1$. There are two cases.

If $p>e_jm$, then for $j=1$ the last two labels are binary, as both sets
lie in $[m]$. For $j\ge2$,
\[
                 e_jm<p\le e_jn\le e_jQm=e_{j-1}m ,
\]
so the preceding pair $(b,d)$ is evaluated in row $j-1$.

If $p\le e_jm$, then $p>e_{j+1}n\ge e_{j+1}m$, so the preceding row
is again $j$. The last line of~\eqref{eq:finite} applies. Its loss of
$300000$ is confined to the interval $(e_jn/Q,e_jm]$, since
$e_{j+1}\ge e_j/Q$ also for $j=6$.

Let $U(n,p;a,b)$ denote $U_j(a,b)$ on $I_j(n)$ and zero
off the union of these intervals. Thus for $p\in I_j(n)$,
\[
 \sigma(a,b,d)\ge T_j+U(n,p;a,b)-Q U(m,p;b,d)
        -300000\sum_{i=1}^{6}\ind_{\{e_i n/Q<p\le e_i m\}} .
\]
This holds also for $j=0$ by the binary case and $U_0=0$.

\newpage
\section{Summation and descent}

For $A,B\subseteq[n]$ put
\[
 P_n(A,B)=\sum_{j=0}^6\sum_{p\in I_j(n)}
             U_j(\ell_p(A),\ell_p(B))\log p .
\]
Write $P_n=P_n(A,B)$ and $P_m=P_m(B,C)$. By~\eqref{eq:pnt} and
$0\le U_j\le300000$ we have $0\le P_m\le300001m$.
Summing the contributions of $T_j$ gives at least
\[
 n\sum_{j=0}^6 T_j(e_j-e_{j+1}-2\tau)\ \ge\ 776342.78\,n .
\]
All endpoints of the six possible overlap intervals are in $[n/4,n]$.
Their total prime weight, counting multiplicity, is bounded by
\[
 \sum_{j=1}^6\bigl(\theta(e_jm)-\theta(e_jn/Q)\bigr)
   \le 3(m-n/Q)+12\tau n ,
\]
since $e_j\le1/2$. We may subtract $QP_m$ in full, even for primes
outside $(n/3,n]$, by nonnegativity. Thus~\eqref{eq:finite} gives
\begin{equation}\label{eq:lower}
 \mathcal B\ge 776342.78\,n+P_n-QP_m
                -300000\big(3(m-n/Q)+12\tau n\big).
\end{equation}

\lead{The decreasing quantity}
Set $H=521963c$, $J=2187852c$, $u=Qm-n\ge0$, and define
\[
             S_m=\frac{P_m+Hn}{m},\qquad S_n=\frac{P_n+Hv}{n}.
\]
In particular $0\le S_m\le300001+HQ<10^6$. Since
$nS_m=QP_m+QHn-uS_m$, combining~\eqref{eq:upper} and~\eqref{eq:lower}
yields
\begin{align*}
 n(S_m-S_n)\ &\ge
    \bigl(776342.78+HQ+936605c+J/Q-3646420\bigr)n\\
  &\quad+\left((J-900000)/Q-300001-HQ\right)u\\
  &\quad-(3646420+3600000)\tau n-4\cdot3646420 .
\end{align*}
The coefficient of $n$ on the first line exceeds $0.276$ and that of
$u$ exceeds $59000$. Since $n\ge10^{14}$, we have $S_n+1/5\le S_m$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:rat}]
Suppose $E(i)\ge c$ on $[X,2^{5\,000\,003}X]$. The first two steps give
$X<m<n\le4X$. At this point $n\le Qm$ by~\eqref{eq:ratio}. Each further
step at most doubles the cutoff by~\eqref{eq:deep2}, preserves the ratio
bound and decreases $S$ by at least $1/5$. We can therefore take
$5\,000\,001$ further steps. This is impossible for a nonnegative quantity
initially at most $10^6$.
\end{proof}

\lead{Choice of weights}
One can find the two tables by fixing $Q$ first. Let $\alpha,\beta,\gamma$
be the sums of the weights grouped by the largest entry used in a form,
as in~\eqref{eq:upper}. Normalize provisionally by
$\alpha Q+\beta+\gamma/Q=1$. The search minimizes
\[
        \alpha+\beta+\gamma-\sum_{j=0}^6 T_j(e_j-e_{j+1})
\]
subject to the first three lines of~\eqref{eq:finite}, with nonnegative
form weights and the indicated classes of pairs. These are linear
constraints. Rescaling and rounding give candidate integers. Only the
displayed inequalities for the resulting integers are needed in the proof.

\newpage
\thispagestyle{last}
\section{Formal verification}

The accompanying project uses Lean 4.34.1. The main declarations, in the
namespace \lcode{UnitFractions}, are as follows.
\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}ll@{}}
\toprule
\co Statement & \co Lean declarations\\
\midrule
Theorem~\ref{th:density} & \texttt{threshold\_density}, \texttt{no\_positive\_limit}\\
Theorem~\ref{th:small} & \texttt{small\_signed\_sums}, \texttt{weighted\_local}\\
Theorem~\ref{th:band} & \texttt{relative\_band}\\
Theorem~\ref{th:rat} & \texttt{grid\_window}, \texttt{rational\_liminf}\\
Corollaries~\ref{cor:levels} and~\ref{cor:jump} & \texttt{bounded\_depths}, \texttt{jump\_bound}, \texttt{large\_jumps}\\
Scaled depths & \texttt{spectrum\_bound}, \texttt{countable\_spectrum}\\
Original formulation & \texttt{admissible\_eq}, \texttt{no\_admissible\_limit}\\
\bottomrule
\end{tabular}
\end{center}
For Theorem~\ref{th:density}, the two endpoint conditions are expressed by
eventual inequalities with arbitrary positive tolerance. Theorem~\ref{th:rat}
uses \lcode{WeakPNT} from~\cite{PNT} and can be checked separately. For
Lemma~\ref{lem:height}, the project imports the proof
\lcode{verifiedRationalHeightBound} from~\cite{astra} after replaying the
required declarations from~\cite{MIT}. The exact question in~\cite{formal}
is restated in \lcode{StatementCheck.lean}.

\lead{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof
came from GPT-6 (Codex). The author is responsible for the content.

\end{document}